\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\dd}{\mathcal D}
\newcommand{\score}{\operatorname{score}}
\title{Maximizing the Minimal Winning Probability in a Nontransitive Cycle of Three Texas Hold'em Hands}
\usepackage{longtable}\usepackage[hidelinks]{hyperref}
\author{S\'andor Boz\'oki, Mikl\'os Schmidt}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Three fixed Texas Hold'em hands can exhibit a cycle of strict pairwise winning probabilities even though every board induces a transitive showdown ranking. We ask how large the smallest of the three probabilities can be when all six hole cards are removed from the deck. We find a unique optimum, up to player and suit permutations, of $772\,685/1\,370\,754$ and give an exhaustive algorithm for finding the maximum and the first 100 inequivalent triples, including ties. The algorithm enumerates boards for only $47\,008$ unordered hand-pair representatives. Inclusion--exclusion then accounts for every possible third hand without further showdown evaluations. We establish the coverage of the algorithm independently of its numerical output. The winner exceeds the runner-up by only 82 boards. The strongest cycle reported in Schmidt's 2013 thesis ranks third. All 101 classes through rank 100 share a pocket pair and a suited hand containing a third card of that rank.
\end{abstract}

\section{Introduction and related work}
Which three starting hands make the strongest game of rock--paper--scissors in Texas Hold'em? The answer depends on what happens to the six cards when only two hands are compared. In our model the third player may be ignored at showdown, but that player's cards cannot return to the deck. This choice changes the weakest edge of the winning cycle by nearly six percentage points.

The question belongs to the study of cyclic comparisons of random variables. Steinhaus and Trybu\l a and, subsequently, Trybu\l a studied the three-variable paradox \cite{steinhaus,trybula}. Usiskin formulated a max--min problem for cyclic preferences \cite{usiskin}. Nontransitive dice provide a familiar example \cite{gardner,bozoki2014nontransitive}. Independent rolls, however, are not an adequate model for the three showdown ranks: each is a function of the same five community cards. A bound proved under independence cannot simply be transferred to this setting. \cite{bozok}

Examples of cyclic starting-hand comparisons appear in the poker literature \cite{hill,ethier}. The direct antecedent of our optimization problem is the 2013 master's thesis of Mikl\'os Schmidt \cite{schmidt}. Schmidt distinguished strict wins from split-pot equity and examined how excluding the third hand affects a cycle. The search first screened candidates using ordinary heads-up comparisons. Its strongest reported six-card-exclusion cycle had a minimum of $772264$ wins.

More recently, Bartholdi and Mikhailov \cite{topology} studied the topology of the relation obtained by comparing two hands over the $\binom{48}{5}$ possible boards. Their construction detects complex patterns of dominance, including a subcomplex homeomorphic to a four-sphere. Here both the magnitude of a probability and its dependence on the excluded hand matter. A single directed graph on starting hands does not record this information. We instead index each directed comparison by the excluded two-card set. This permits an exhaustive search without imposing a heads-up dominance condition.

\section{The probability space}
Let $\dd$ be a standard deck of 52 distinct cards. A hand is an unordered two-element subset of $\dd$. Fix three pairwise disjoint hands $A,B,C$ and draw a five-card board $U$ uniformly from the remaining 46 cards. There are
\[
 D=\binom{46}{5}=1\,370\,754
\]
equiprobable boards. Write $r(H,U)$ for the standard poker rank of the best five-card subset of $H\cup U$, with larger values denoting stronger hands. Playing the board is allowed. Suits have no precedence.

Define
\[
 n_{AB\mid C}=\#\{U:r(A,U)>r(B,U)\},\qquad p_{AB\mid C}=n_{AB\mid C}/D.
\]
The subscript after the bar records two unavailable cards, not a condition on the third player's showdown rank. If $C$ wins the pot and $A$ beats $B$, the board still contributes to $n_{AB\mid C}$. A tie contributes to neither direction. Thus these probabilities are neither three-way pot equities nor ordinary heads-up equities.

For an unordered triple define the integer score
\begin{align*}
 s_+&=\min(n_{AB\mid C},n_{BC\mid A},n_{CA\mid B}),\\
 s_-&=\min(n_{BA\mid C},n_{CB\mid A},n_{AC\mid B}),\\
 \score(A,B,C)&=\max(s_+,s_-).
\end{align*}
Cyclic relabeling preserves each minimum; reversing the order interchanges them. The objective is $F^*=\max\score(A,B,C)/D$. We also seek the 100 highest-scoring triples modulo player permutations and simultaneous suit permutations. Equal scores alone do not imply equivalence.

\section{A concrete cycle and a general bound}
Consider
\[
 A=2\clubsuit\,2\diamondsuit,\qquad B=2\heartsuit\,A\heartsuit,\qquad C=T\clubsuit\,Q\diamondsuit,
\]
where $T$ denotes ten. Table~\ref{tab:ref} gives the counts obtained by enumerating the boards. The pair-based algorithm below reproduces all six strict counts.
\begin{table}[ht]
\centering
\begin{tabular}{lrrr}
\toprule
Ordered pair $(X,Y)$ & $X$ wins & $Y$ wins & Tie \\
\midrule
$(A,B)$ & 816642 & 530647 & 23465 \\
$(B,C)$ & 778567 & 585365 & 6822 \\
$(C,A)$ & 772685 & 581339 & 16730 \\
\bottomrule
\end{tabular}
\caption{All comparisons use the same set of $D$ boards.}\label{tab:ref}
\end{table}

The weakest edge is $C$ against $A$. The other two edges exceed it by $43\,957$ and $5\,882$ boards, respectively. The placement of the third deuce illustrates why the shared deck matters: when $C$ faces the pocket pair, only one deuce remains available on the board.

\begin{proposition}
The optimum satisfies
\[
 0.5636934125\ldots=\frac{772\,685}{1\,370\,754}\le F^*\le\frac23.
\]
\end{proposition}
\begin{proof}
The example gives the lower bound. On each board, at most two of the strict inequalities $r(A,U)>r(B,U)$, $r(B,U)>r(C,U)$ and $r(C,U)>r(A,U)$ hold. Summing the indicators and taking expectations bounds the sum of the three probabilities by two. Their minimum is at most their average. The same argument applies to the reverse orientation.
\end{proof}

\section{Removing the third hand by inclusion--exclusion}
Fix $A,B$ and let $L=\dd\setminus(A\cup B)$. At this stage there are $M=\binom{48}{5}=1\,712\,304$ boards. For the ordered comparison $A>B$, let $W$ count winning boards in $L$, $W_x$ those containing $x$, and $W_{xy}$ those containing both $x$ and $y$. For distinct $x,y\in L$,
\begin{equation}\label{eq:sieve}
 n_{AB\mid\{x,y\}}=W-W_x-W_y+W_{xy}.
\end{equation}
Indeed, the two subtractions remove the boards containing either unavailable card but remove their intersection twice. The last term restores one copy. A winning board contributes to five singleton counters and ten pair counters. The reverse direction is accumulated separately because ties are possible.

Equation~\eqref{eq:sieve} supplies all $\binom{48}{2}=1\,128$ entries of a directed comparison table. A useful check, applied separately in both directions, is
\begin{equation}\label{eq:check}
 \sum_{\{x,y\}\subset L}n_{AB\mid\{x,y\}}=\binom{43}{2}W=903W.
\end{equation}
Each winning board leaves exactly 43 cards from which to choose the excluded hand. The check detects some counting errors but cannot by itself validate the hand evaluator.

An optional upper bound follows from $W_{xy}\le\min(W_x,W_y,\binom{46}{3})$. The present implementation stores exact entries instead of pruning during preprocessing. This permits a change of threshold without repeating any showdown evaluation.

\section{Suit symmetry and the number of pair representatives}
There are $\binom{52}{2}\binom{50}{2}/2=812\,175$ unordered disjoint pairs and
\[
 \frac{1}{6}\binom{52}{2}\binom{50}{2}\binom{48}{2}=305\,377\,800
\]
unordered disjoint triples. The group $S_4$ acts by applying the same permutation of suits to every card. This action preserves ranks, flushes and the uniform board measure. Permuting suits independently in different hands would not preserve the problem.

\begin{proposition}
There are exactly $47\,008$ suit orbits of unordered disjoint hand pairs.
\end{proposition}
\begin{proof}
A hand pair is a four-card set together with one of its three perfect matchings. For a suit permutation let $f,t,q$ count its card cycles of lengths one, two and four. An invariant four-card set must be a union of cycles. Four fixed points admit three invariant matchings, a two-cycle and two fixed points admit one, two two-cycles admit three, and a four-cycle admits only the matching of opposite points. A three-cycle and a fixed point admit none. Thus the fixed-pair count is
\[
 3\binom f4+t\binom f2+3\binom t2+q.
\]
Each suit cycle occurs once per rank. Substitution gives the following counts.
\begin{center}
\begin{tabular}{lrr}
\toprule
Suit cycle type & Class size & Fixed pairs per element\\
\midrule
$1^4$ & 1 & 812175\\
$2\,1^2$ & 6 & 49309\\
$2^2$ & 3 & 975\\
$3\,1$ & 8 & 2145\\
$4$ & 6 & 13\\
\bottomrule
\end{tabular}
\end{center}
Burnside's lemma gives $(812175+6\cdot49309+3\cdot975+8\cdot2145+6\cdot13)/24=47008$.
\end{proof}

\section{Exhaustive enumeration and ranking}
Number the cards from zero in increasing rank order, using clubs, diamonds, hearts and spades within each rank. Number the two-card hands in lexicographic order. For each pair, minimize the sorted pair of hand indices over the 24 suit permutations. Store a minimizing permutation as well as the representative. To look up a directed edge, apply that same permutation to the excluded hand and account for any reversal of the two compared hands. If several permutations minimize the pair, they yield the same count by suit invariance.

\begin{enumerate}
\item For each pair representative, enumerate the $M$ boards and store both directions of~\eqref{eq:sieve} for every disjoint third hand.
\item For each representative $(A,B)$ and disjoint $C$, discard the extension if both $n_{AB\mid C}$ and $n_{BA\mid C}$ are below the integer threshold $T$.
\item Retrieve the other four counts and evaluate both cycle minima. For each score at least $T$, minimize the sorted triple of hand indices over all suit permutations and insert the resulting key into a set.
\item If the set contains fewer than 100 keys, lower $T$ and repeat the scan, reusing the tables. Otherwise sort the distinct keys by decreasing score and retain every score at least as large as the 100th entry.
\end{enumerate}

\begin{theorem}[Coverage and cutoff]
Assume the directed tables are correct. For any threshold $T$, the scan returns exactly one key for every triple orbit scoring at least $T$. If at least 100 keys survive, the reported maximum and the first 100 entries, including all ties at the cutoff, are globally correct.
\end{theorem}
\begin{proof}
Take any triple and choose two of its hands. A simultaneous suit permutation maps this pair to a stored representative, possibly exchanging the two hands. The transformed third hand is one of the 1,128 extensions examined there. Either orientation of a cycle uses one direction of the chosen pair, so the early rejection cannot discard a score of at least $T$. Exact lookups recover the remaining comparisons. Taking both minima makes the score independent of the initial ordering. Two triples have the same canonical key precisely when they differ by a suit permutation and a player permutation. Finally, every omitted score is strictly below $T$, whereas the 100th retained score is at least $T$.
\end{proof}

\section{Computational protocol and status}
The search uses \texttt{holdem\_global.py}, Python, NumPy and SQLite. The evaluator represents each suit by a 13-bit rank mask and compares hand categories followed by the relevant tie breakers. It treats ace--low straights separately. Boards are processed in blocks of at most 65,536. The preprocessing workload is $47\,008M=80\,491\,986\,432$ board comparisons. Each complete ranking scan covers $53\,025\,024$ pair extensions before filtering. These extensions are not distinct triple orbits.

The initial threshold is $750\,000$ (approximately $54.7144\%$), reduced in steps of $10\,000$ if necessary. The implementation stops with an error rather than continuing at or below $D/2$ if it still has fewer than 100 keys. It stores pair tables with SHA-256 checksums and checks~\eqref{eq:check} when computing each table. A checksum protects stored bytes against accidental corruption, not against a systematic programming error.

\section{Results}
\begin{theorem}[Computer-assisted maximum]
For the common-board strict-win model,
\[
 F^*=\frac{772685}{1370754}=0.5636934125306219\ldots .
\]
Up to simultaneous suit permutation and player relabeling, the sole maximizing triple is the one in Table~\ref{tab:ref}.
\end{theorem}
\begin{proof}[Computational proof]
The exhaustive scan described above returned a largest score of 772685 and a second score of 772603. The 100th entry scored 759655, above the initial threshold of 750000, so no decrease was necessary. By the coverage theorem, any additional maximizer would occur as a distinct key at the top of the ranking. Only one such key occurs. Table~\ref{tab:ref} supplies the attaining counts.
\end{proof}

\subsection{An 82-board margin}
The first three representatives have the same $A=2\clubsuit 2\diamondsuit$ and $B=2\heartsuit A\heartsuit$. Changing $C$ changes even the comparison of $A$ with $B$:
\begin{center}
\begin{tabular}{clrrr}
\toprule
Rank & $C$ & $A>B$ & $B>C$ & $C>A$\\\midrule
1 & $T\clubsuit Q\diamondsuit$ &816642&778567&\textbf{772685}\\
2 & $9\clubsuit J\diamondsuit$ &815679&783312&\textbf{772603}\\
3 & $9\clubsuit K\clubsuit$ &815572&\textbf{772264}&772963\\\bottomrule
\end{tabular}
\end{center}
The runner-up gains 4,745 wins on $B>C$ but loses 82 on the binding edge $C>A$. The third row is Schmidt's configuration \cite{schmidt}: map his diamonds to clubs, clubs to diamonds and spades to hearts. The optimum improves on it by 421 boards, or approximately 0.03071 percentage points. The third hand in that row beats the pair more often than the winning third hand does, but leaves $B>C$ as the limiting comparison.

\subsection{Quantifying card removal}
For the maximizer, compare the ordinary two-hand count over $M$ boards with the count over $D$ boards after the other two cards are excluded. The denominators differ, so the relevant change is the difference of probabilities, not of counts.
\begin{center}
\begin{tabular}{lrrr}\toprule
Edge & Ordinary (\%) & Six cards out (\%) & Change (pp)\\\midrule
$A>B$ & 61.2475 & 59.5761 & -1.6714\\
$B>C$ & 58.2871 & 56.7984 & -1.4887\\
$C>A$ & 50.4229 & 56.3693 & +5.9464\\
\bottomrule\end{tabular}
\end{center}
The ordinary numerators are 1,048,744, 998,053 and 863,394, respectively. Excluding $B$ removes a deuce and an ace. The increase on $C>A$ measures their joint effect, not the effect of the deuce alone. This triple already forms a strict cycle in ordinary heads-up play; the common deck substantially strengthens its weakest edge.

\subsection{Structure through rank 100}
Two classes tie at rank 100, giving 101 classes and 87 distinct scores. Every class has a pocket pair $xx$ and a suited hand $xY$ containing a third card of the same rank. The cross-tabulation counts classes, not physical deals.
\begin{center}
\begin{tabular}{lrrrrr}\toprule
Pair & $Y=A$ & $Y=K$ & $Y=Q$ & $Y=J$ & Total\\\midrule
$22$&41&16&6&2&65\\
$33$&17&3&1&0&21\\
$44$&10&1&0&0&11\\
$55$&4&0&0&0&4\\\midrule
Total&72&20&7&2&101\\\bottomrule
\end{tabular}
\end{center}
The third hand is suited in 24 classes and offsuit in 77. The unique weakest edge is $C>A$ in 57 classes and $B>C$ in 44; it is never $A>B$. These statements concern the observed upper tail, not all cycles. No such pattern was imposed on the search.

\section{Discussion}
The result settles the strict-win problem for a fixed six-card exclusion set. It does not optimize the share of a split pot, the probability of beating both opponents simultaneously, or any betting strategy. For half-credit ties, the same tables would suffice: twice the equity numerator for $A$ against $B$ is $D+n_{AB\mid C}-n_{BA\mid C}$. The entire ranking would need to be recomputed, since the strict-win cutoff need not retain the best equity cycles. A separate question is whether a structural argument can explain why all classes at the reported cutoff contain three cards of one low rank.

\section{Reproducibility}
The output \texttt{top100.csv} gives the competition rank, hands ordered along the stronger cycle, integer score, common denominator, decimal probability and counts in the order $AB,BC,CA,BA,CB,AC$. The integers determine the ranking. A reader can verify a listed score directly by enumerating the $D$ boards after removing the six cards. This local verification does not rule out a missing higher score; reproducing the global claim requires the exhaustive scan or an independent equivalent calculation.

All 101 exported rows were checked for score, rank and suit-orbit distinctness. The six counts for each of the first three triples were recomputed using the same pair evaluator. These checks are not an independent replication of the full scan.

The SHA-256 digest of the search source used to specify this protocol is
\begin{center}\small\ttfamily
c31d558b62ff26ba47bda12a57fea4c9\allowbreak 7d5f0ba6738cc2acdf7612e8529c0506
\end{center}

\clearpage\appendix
\section{Highest-scoring triples, including ties at rank 100}
Suit codes are c (clubs), d (diamonds), h (hearts) and s (spades). Each column $XY$ counts strict wins by $X$ over $Y$ with the remaining hand excluded. Divide by $1\,370\,754$ for probabilities. Equal scores receive the same rank.
\begingroup\footnotesize\setlength{\tabcolsep}{3pt}
\begin{longtable}{rlllrrrrrrr}
\toprule Rank & $A$ & $B$ & $C$ & Score & AB & BC & CA & BA & CB & AC\\\midrule\endhead
\bottomrule\endfoot
1 & \texttt{2c2d} & \texttt{2hAh} & \texttt{TcQd} & 772685 & 816642 & 778567 & 772685 & 530647 & 585365 & 581339 \\
2 & \texttt{2c2d} & \texttt{2hAh} & \texttt{9cJd} & 772603 & 815679 & 783312 & 772603 & 531877 & 580864 & 576993 \\
3 & \texttt{2c2d} & \texttt{2hAh} & \texttt{9cKc} & 772264 & 815572 & 772264 & 772963 & 531528 & 590994 & 585182 \\
4 & \texttt{2c2d} & \texttt{2hAh} & \texttt{8cTd} & 771827 & 816076 & 778968 & 771827 & 531877 & 585579 & 573075 \\
5 & \texttt{2c2d} & \texttt{2hKh} & \texttt{8cTd} & 771637 & 831638 & 772011 & 771637 & 509924 & 588625 & 573391 \\
6 & \texttt{4c4d} & \texttt{4hAh} & \texttt{8c9d} & 769129 & 824648 & 769129 & 771536 & 513236 & 595401 & 578850 \\
7 & \texttt{3c3d} & \texttt{3hAh} & \texttt{8c9d} & 769128 & 819408 & 769128 & 775489 & 522787 & 595401 & 570199 \\
8 & \texttt{2c2d} & \texttt{2hAh} & \texttt{8c9d} & 769127 & 814423 & 769127 & 779873 & 533522 & 595400 & 560432 \\
9 & \texttt{2c2d} & \texttt{2hAh} & \texttt{7c9d} & 768935 & 814256 & 780276 & 768935 & 533522 & 583641 & 570237 \\
10 & \texttt{2c2d} & \texttt{2hAh} & \texttt{8cQc} & 768106 & 815977 & 768106 & 772241 & 531528 & 595455 & 581675 \\
11 & \texttt{5c5d} & \texttt{5hAh} & \texttt{9cTd} & 767787 & 829002 & 767787 & 769644 & 502872 & 597197 & 587669 \\
12 & \texttt{4c4d} & \texttt{4hAh} & \texttt{9cTd} & 767786 & 824881 & 767786 & 773957 & 511415 & 597197 & 580134 \\
13 & \texttt{3c3d} & \texttt{3hAh} & \texttt{9cTd} & 767785 & 821060 & 767785 & 778845 & 521142 & 597196 & 571483 \\
14 & \texttt{2c2d} & \texttt{2hQh} & \texttt{7c9d} & 767381 & 825594 & 768815 & 767381 & 510908 & 586967 & 572107 \\
15 & \texttt{2c2d} & \texttt{2hKh} & \texttt{7c9d} & 767191 & 829986 & 768293 & 767191 & 511569 & 591881 & 572107 \\
16 & \texttt{2c2d} & \texttt{2hKh} & \texttt{TcQd} & 767076 & 833396 & 768215 & 767076 & 507632 & 591936 & 586991 \\
17 & \texttt{2c2d} & \texttt{2hAh} & \texttt{7cKc} & 767047 & 815573 & 778405 & 767047 & 531528 & 584601 & 590631 \\
18 & \texttt{2c2d} & \texttt{2hAh} & \texttt{JcQd} & 766982 & 816413 & 783441 & 766982 & 530647 & 580273 & 586811 \\
19 & \texttt{2c2d} & \texttt{2hKh} & \texttt{9cJd} & 766922 & 832433 & 772960 & 766922 & 508862 & 587435 & 582645 \\
20 & \texttt{3c3d} & \texttt{3hAh} & \texttt{8cTd} & 766363 & 821061 & 778969 & 766363 & 521142 & 585580 & 582842 \\
21 & \texttt{2c2d} & \texttt{2hQh} & \texttt{8cTd} & 766336 & 828438 & 769138 & 766336 & 508201 & 587236 & 578727 \\
22 & \texttt{3c3d} & \texttt{3hKh} & \texttt{8cTd} & 766173 & 836893 & 772012 & 766173 & 499996 & 588626 & 583158 \\
23 & \texttt{2c2d} & \texttt{2hAh} & \texttt{9cTd} & 765827 & 815847 & 765827 & 785845 & 531877 & 598506 & 559442 \\
24 & \texttt{3c3d} & \texttt{3hAh} & \texttt{8c9s} & 765794 & 821448 & 765794 & 768276 & 521105 & 599248 & 578343 \\
24 & \texttt{3c3d} & \texttt{3hAh} & \texttt{8s9c} & 765794 & 821447 & 765794 & 768236 & 521105 & 599249 & 578384 \\
26 & \texttt{2c2d} & \texttt{2hAh} & \texttt{8c9s} & 765793 & 816333 & 765793 & 772620 & 531840 & 599248 & 568295 \\
26 & \texttt{2c2d} & \texttt{2hAh} & \texttt{8s9c} & 765793 & 816344 & 765793 & 772620 & 531840 & 599248 & 568295 \\
28 & \texttt{2c2d} & \texttt{2hAh} & \texttt{TcQs} & 765703 & 818591 & 775182 & 765703 & 528905 & 589264 & 588933 \\
28 & \texttt{2c2d} & \texttt{2hAh} & \texttt{TsQc} & 765703 & 818613 & 775182 & 765703 & 528905 & 589264 & 588933 \\
30 & \texttt{2c2d} & \texttt{2hAh} & \texttt{9cJs} & 765614 & 817645 & 779924 & 765614 & 530129 & 584766 & 584593 \\
30 & \texttt{2c2d} & \texttt{2hAh} & \texttt{9sJc} & 765614 & 817590 & 779916 & 765614 & 530196 & 584774 & 584593 \\
32 & \texttt{2c2d} & \texttt{2hAh} & \texttt{8sKs} & 765575 & 819315 & 765575 & 766978 & 528410 & 598438 & 591872 \\
33 & \texttt{3c3d} & \texttt{3hAh} & \texttt{8cQc} & 765140 & 820998 & 768107 & 765140 & 520793 & 595455 & 591099 \\
34 & \texttt{5c5d} & \texttt{5hAh} & \texttt{TcJd} & 764900 & 828773 & 764900 & 765419 & 501466 & 600487 & 594289 \\
35 & \texttt{4c4d} & \texttt{4hAh} & \texttt{TcJd} & 764899 & 826072 & 764899 & 770523 & 510185 & 600486 & 586754 \\
36 & \texttt{2c2d} & \texttt{2hAh} & \texttt{8cTs} & 764760 & 818052 & 775590 & 764760 & 530129 & 589471 & 580752 \\
36 & \texttt{2c2d} & \texttt{2hAh} & \texttt{8sTc} & 764760 & 817997 & 775582 & 764760 & 530196 & 589479 & 580752 \\
38 & \texttt{2c2d} & \texttt{2hKh} & \texttt{8cTs} & 764571 & 833615 & 768644 & 764571 & 508176 & 592507 & 581067 \\
38 & \texttt{2c2d} & \texttt{2hKh} & \texttt{8sTc} & 764571 & 833494 & 768628 & 764571 & 508299 & 592523 & 581067 \\
40 & \texttt{3c3d} & \texttt{3hAh} & \texttt{9cJd} & 764523 & 820892 & 785270 & 764523 & 521142 & 579554 & 589034 \\
41 & \texttt{4c4d} & \texttt{4hAh} & \texttt{9cTs} & 764472 & 827082 & 764472 & 766797 & 509667 & 601034 & 588430 \\
42 & \texttt{3c3d} & \texttt{3hAh} & \texttt{9cTs} & 764471 & 823166 & 764471 & 771645 & 519394 & 601034 & 579611 \\
43 & \texttt{4c4d} & \texttt{4hAh} & \texttt{9sTc} & 764464 & 827004 & 764464 & 766757 & 509734 & 601043 & 588471 \\
44 & \texttt{3c3d} & \texttt{3hAh} & \texttt{9sTc} & 764463 & 823100 & 764463 & 771645 & 519461 & 601042 & 579611 \\
45 & \texttt{4c4d} & \texttt{4hAh} & \texttt{8s9c} & 764333 & 826842 & 765795 & 764333 & 511564 & 599249 & 587194 \\
46 & \texttt{4c4d} & \texttt{4hAh} & \texttt{8c9s} & 764323 & 826771 & 765795 & 764323 & 511554 & 599248 & 587203 \\
47 & \texttt{3c3d} & \texttt{3hAh} & \texttt{TcQd} & 763525 & 821855 & 780525 & 763525 & 519912 & 584055 & 593380 \\
48 & \texttt{3c3d} & \texttt{3hAh} & \texttt{9cKc} & 763387 & 820821 & 774114 & 763387 & 520793 & 589727 & 596730 \\
49 & \texttt{2c2d} & \texttt{2hAh} & \texttt{6sKs} & 763177 & 818835 & 763177 & 764556 & 530307 & 600161 & 593546 \\
50 & \texttt{3c3d} & \texttt{3hAh} & \texttt{7c8d} & 762990 & 820827 & 762990 & 772685 & 522963 & 601081 & 568178 \\
51 & \texttt{2c2d} & \texttt{2hAh} & \texttt{7c8d} & 762989 & 814424 & 762989 & 775990 & 533522 & 601081 & 558411 \\
52 & \texttt{3c3d} & \texttt{3hAh} & \texttt{TcJd} & 762941 & 822023 & 762941 & 777883 & 519912 & 601796 & 575829 \\
53 & \texttt{2c2d} & \texttt{2hAh} & \texttt{7cQc} & 762641 & 815802 & 778405 & 762641 & 531528 & 584589 & 590631 \\
54 & \texttt{2c2d} & \texttt{2hAh} & \texttt{9cTs} & 762502 & 817823 & 762502 & 778577 & 530129 & 602345 & 567320 \\
55 & \texttt{2c2d} & \texttt{2hAh} & \texttt{9sTc} & 762494 & 817757 & 762494 & 778577 & 530196 & 602353 & 567320 \\
55 & \texttt{5c5d} & \texttt{5hAh} & \texttt{9sTc} & 762494 & 831251 & 764465 & 762494 & 501201 & 601043 & 596081 \\
57 & \texttt{5c5d} & \texttt{5hAh} & \texttt{9cTs} & 762484 & 831258 & 764473 & 762484 & 501124 & 601034 & 596090 \\
58 & \texttt{3c3d} & \texttt{3hAh} & \texttt{QcKc} & 762361 & 821553 & 762361 & 764945 & 519511 & 601099 & 594856 \\
59 & \texttt{2c2d} & \texttt{2hAh} & \texttt{7cJc} & 762187 & 815978 & 762187 & 774360 & 531528 & 600945 & 574559 \\
60 & \texttt{4c4d} & \texttt{4hKh} & \texttt{8c9d} & 762172 & 840615 & 762172 & 771346 & 492897 & 598447 & 579166 \\
61 & \texttt{3c3d} & \texttt{3hKh} & \texttt{8c9d} & 762171 & 835240 & 762171 & 775299 & 501641 & 598447 & 570515 \\
62 & \texttt{2c2d} & \texttt{2hKh} & \texttt{8c9d} & 762170 & 829985 & 762170 & 779683 & 511569 & 598446 & 560748 \\
63 & \texttt{2c2d} & \texttt{2hJh} & \texttt{7c9d} & 762080 & 822394 & 762797 & 762080 & 509077 & 586463 & 577443 \\
64 & \texttt{2c2d} & \texttt{2hAh} & \texttt{7c9s} & 761849 & 816167 & 776879 & 761849 & 531840 & 587541 & 577936 \\
65 & \texttt{2c2d} & \texttt{2hAh} & \texttt{7s9c} & 761809 & 816166 & 776879 & 761809 & 531840 & 587542 & 577977 \\
66 & \texttt{2c2d} & \texttt{2hQh} & \texttt{9cJd} & 761693 & 829233 & 770087 & 761693 & 507139 & 586046 & 587981 \\
67 & \texttt{4c4d} & \texttt{4hAh} & \texttt{TcJs} & 761599 & 828256 & 761599 & 763398 & 508443 & 604320 & 595013 \\
67 & \texttt{4c4d} & \texttt{4hAh} & \texttt{TsJc} & 761599 & 828267 & 761599 & 763398 & 508443 & 604320 & 595013 \\
69 & \texttt{3c3d} & \texttt{3hKh} & \texttt{8cQc} & 761490 & 836822 & 761490 & 764953 & 499647 & 598430 & 591410 \\
70 & \texttt{2c2d} & \texttt{2hKh} & \texttt{8cQc} & 761489 & 831531 & 761489 & 772054 & 509575 & 598430 & 581986 \\
71 & \texttt{2c2d} & \texttt{2hKh} & \texttt{JcQd} & 761373 & 833167 & 773089 & 761373 & 507632 & 586844 & 592463 \\
72 & \texttt{2c2d} & \texttt{2hAh} & \texttt{6cTc} & 761113 & 815973 & 761113 & 766170 & 533357 & 601995 & 578106 \\
73 & \texttt{2c2d} & \texttt{2hAh} & \texttt{7hTh} & 761107 & 856113 & 763380 & 761107 & 490664 & 598594 & 582763 \\
73 & \texttt{2c2d} & \texttt{2hJh} & \texttt{8cTd} & 761107 & 825238 & 763660 & 761107 & 506370 & 585847 & 584063 \\
75 & \texttt{2c2d} & \texttt{2hAh} & \texttt{7cTd} & 761033 & 815909 & 790117 & 761033 & 531877 & 573820 & 582880 \\
76 & \texttt{2c2d} & \texttt{2hAh} & \texttt{TcJd} & 760983 & 816810 & 760983 & 785963 & 530647 & 603106 & 563788 \\
77 & \texttt{2c2d} & \texttt{2hKh} & \texttt{7cQc} & 760969 & 831532 & 771898 & 760969 & 509575 & 587604 & 592427 \\
78 & \texttt{4c4d} & \texttt{4hAh} & \texttt{8cJc} & 760877 & 826618 & 760877 & 762576 & 511242 & 603282 & 593833 \\
79 & \texttt{3c3d} & \texttt{3hQh} & \texttt{8cTd} & 760872 & 833693 & 769139 & 760872 & 499350 & 587237 & 588494 \\
80 & \texttt{2c2d} & \texttt{2hAh} & \texttt{ThKh} & 760805 & 856728 & 770344 & 760805 & 489485 & 591617 & 596815 \\
81 & \texttt{2c2d} & \texttt{2hAh} & \texttt{5c8c} & 760522 & 822266 & 767539 & 760522 & 528619 & 595409 & 574004 \\
82 & \texttt{2c2d} & \texttt{2hAh} & \texttt{QcKc} & 760511 & 816304 & 760511 & 774521 & 530246 & 602366 & 583308 \\
83 & \texttt{2c2d} & \texttt{2hAh} & \texttt{8cKc} & 760414 & 815801 & 784423 & 760414 & 531528 & 579000 & 597747 \\
84 & \texttt{2c2d} & \texttt{2hQh} & \texttt{7c9s} & 760301 & 827571 & 765437 & 760301 & 509160 & 590849 & 579799 \\
85 & \texttt{2c2d} & \texttt{2hQh} & \texttt{7s9c} & 760261 & 827449 & 765421 & 760261 & 509272 & 590866 & 579840 \\
86 & \texttt{2c2d} & \texttt{2hKh} & \texttt{TcQs} & 760116 & 835340 & 764844 & 760116 & 505895 & 595822 & 594563 \\
86 & \texttt{2c2d} & \texttt{2hKh} & \texttt{TsQc} & 760116 & 835362 & 764844 & 760116 & 505895 & 595822 & 594563 \\
88 & \texttt{2c2d} & \texttt{2hKh} & \texttt{7c9s} & 760112 & 831897 & 764917 & 760112 & 509887 & 595761 & 579799 \\
89 & \texttt{2c2d} & \texttt{2hAh} & \texttt{JcQs} & 760084 & 818362 & 780045 & 760084 & 528905 & 584183 & 594322 \\
89 & \texttt{2c2d} & \texttt{2hAh} & \texttt{JsQc} & 760084 & 818373 & 780045 & 760084 & 528905 & 584183 & 594322 \\
91 & \texttt{2c2d} & \texttt{2hKh} & \texttt{7s9c} & 760072 & 831841 & 764909 & 760072 & 509943 & 595770 & 579840 \\
92 & \texttt{2c2d} & \texttt{2hKh} & \texttt{9cJs} & 759955 & 834394 & 769586 & 759955 & 507119 & 591324 & 590223 \\
92 & \texttt{2c2d} & \texttt{2hKh} & \texttt{9sJc} & 759955 & 834339 & 769578 & 759955 & 507186 & 591332 & 590223 \\
94 & \texttt{3c3d} & \texttt{3hAh} & \texttt{6c9c} & 759936 & 820940 & 760786 & 759936 & 524451 & 602786 & 585652 \\
95 & \texttt{2c2d} & \texttt{2hAh} & \texttt{5s9s} & 759915 & 825790 & 765399 & 759915 & 525457 & 597959 & 580002 \\
96 & \texttt{2c2d} & \texttt{2hAh} & \texttt{9hQh} & 759824 & 855766 & 774639 & 759824 & 490662 & 587515 & 593572 \\
97 & \texttt{2c2d} & \texttt{2hQh} & \texttt{6cTc} & 759725 & 829087 & 759725 & 763387 & 509082 & 596000 & 581263 \\
98 & \texttt{3c3d} & \texttt{3hAh} & \texttt{7c8s} & 759656 & 822866 & 759656 & 765405 & 521281 & 604918 & 576393 \\
98 & \texttt{3c3d} & \texttt{3hAh} & \texttt{7s8c} & 759656 & 822927 & 759656 & 765415 & 521291 & 604919 & 576384 \\
100 & \texttt{2c2d} & \texttt{2hAh} & \texttt{7c8s} & 759655 & 816345 & 759655 & 768710 & 531840 & 604918 & 566304 \\
100 & \texttt{2c2d} & \texttt{2hAh} & \texttt{7s8c} & 759655 & 816333 & 759655 & 768670 & 531840 & 604919 & 566345 \\
\end{longtable}\endgroup

\begin{thebibliography}{99}
\bibitem{steinhaus}
Steinhaus, H., and Trybula, S. (1959).
On a paradox in applied probabilities.
\emph{Bulletin de l'Acad\'emie Polonaise des Sciences, S\'erie des Sciences Math\'ematiques, Astronomiques et Physiques}, pp.~67--69.

\bibitem{trybula}
Trybula, S. (1961).
On the paradox of three random variables.
\emph{Zastosowania Matematyki}, 5, 321--332.

\bibitem{usiskin}
Usiskin, Z. (1964).
Max-Min Probabilities in the Voting Paradox.
\emph{The Annals of Mathematical Statistics}, 35(2), 857--862.

\bibitem{gardner}
Gardner, M. (1970).
Mathematical Games: The paradox of the nontransitive dice and the elusive principle of indifference.
\emph{Scientific American}, 223(6), 110--114.

\bibitem{hill}
Hill, W. L. (1993).
Scissors, Paper, Rock.
\emph{Card Player}, April 23, p.~56.

\bibitem{ethier}
Ethier, S. N. (2010).
\emph{The Doctrine of Chances: Probabilistic Aspects of Gambling}.
Springer, Berlin and Heidelberg.

\bibitem{schmidt}
Schmidt, M. (2013).
\emph{Intranzitivit\'as a Texas Hold'em p\'okerben} [Intransitivity in Texas Hold'em poker].
Thesis, Faculty of Economics, Corvinus University of Budapest. Supervisor: Boz\'oki S\'andor.
\url{https://szd.lib.uni-corvinus.hu/8125/}

\bibitem{bozoki2014nontransitive}
Boz{\'o}ki, S. (2014).
{Nontransitive dice sets realizing the Paley tournaments for solving Sch{\"u}tte's tournament problem},
\emph{Miskolc Mathematical Notes}, 15(1), 39--50.


\bibitem{topology} 
Bartholdi, L., and Mikhailov, R. (2026).
The topology of poker. 
\emph{Games and Economic Behavior},
155, {1--9}.
    
\end{thebibliography}
\end{document}